\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{listings}
\usepackage{xcolor}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\title{Finite Projective Planes from Incidence Axioms:\\ Duality, Order, Affine Deletion, and Prime-Order Construction}
\author{Jaden Wong}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We present a completely self-contained formalization in Lean~4.37.1 (with no Mathlib and no external imports) of the foundational combinatorial theory of finite projective planes directly from the three classical Veblen--Young incidence axioms. Modeling a finite projective plane as a finite incidence structure $(P, L, I)$ with decidable incidence satisfying unique line join for distinct points, unique point intersection for distinct lines, and the existence of a quadrangle (four distinct points with no three collinear), we prove:
\begin{enumerate}
  \item Exact point--line duality as a strict involution $P^{\vee\vee} = P$ exchanging line sizes and point degrees.
  \item Constant line size, constant point degree, equality of the two, and existence of a unique order $n \ge 2$ such that every line contains $n + 1$ points and every point lies on $n + 1$ lines.
  \item Exact cardinality and total incidence formulas $|P| = |L| = n^2 + n + 1$ and $|I| = (n+1)(n^2 + n + 1)$.
  \item The affine plane deletion theorem: removing any single line $\ell_\infty$ and its incident points yields an affine plane of order $n$ with $n^2$ points, $n^2 + n$ lines, $n$ points per line, unique line join, Playfair's parallel axiom, and non-degeneracy.
  \item The complete prime-order Galois plane construction $\mathrm{PG}(2,p)$ over $\mathbb{Z}/p\mathbb{Z}$ via canonical projective representatives and the modular cross product, instantiated and computationally cross-checked for the Fano plane $\mathrm{PG}(2,2)$, $\mathrm{PG}(2,3)$, and $\mathrm{PG}(2,5)$.
\end{enumerate}
Every definition and theorem is machine-checked from first principles with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and only the standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The standalone Lean~4 package is distributed in \texttt{anc/}.
\end{abstract}

\section{Introduction}

Projective planes are among the most symmetric objects in combinatorics and incidence geometry. Codified axiomatically by Veblen and Young~\cite{VeblenYoung1910} and treated systematically in the classic monographs of Dembowski~\cite{Dembowski1968} and Hughes and Piper~\cite{HughesPiper1973}, the finite theory rests on three remarkably concise incidence axioms: any two distinct points determine a unique line, any two distinct lines meet in a unique point, and there exist four points with no three collinear.

From these three axioms alone follow the principle of duality, the existence of an integer order $n \ge 2$, the exact point and line counts $n^2 + n + 1$, the total incidence count $(n+1)(n^2+n+1)$, and the exact correspondence with finite affine planes of order~$n$ obtained by deleting a line at infinity. Moreover, for every prime~$p$, the classical projective plane $\mathrm{PG}(2,p)$ over $\mathbb{Z}/p\mathbb{Z}$ realizes these axioms with order~$p$.

In this paper we present a completely self-contained, zero-dependency Lean~4.37.1 formalization (\texttt{HexagonPapers.Paper44}, packaged in \texttt{anc/}). No Mathlib or external libraries are imported: all list double-counting lemmas, modular arithmetic (B\'ezout's identity, Euclid's lemma, modular inverses), projective linear algebra over $\mathbb{Z}/p\mathbb{Z}$ (dot and cross products modulo~$p$), and concrete instantiations are proved directly from Lean's core library.

\section{Formal Definitions and Elementary Counting}

We write $\mathrm{Fin}\,m = \{0, 1, \dots, m - 1\}$ and define the complete duplicate-free enumeration \texttt{allFin m := List.finRange m}. Section~1 of \texttt{Paper44.lean} develops elementary list-based counting lemmas over \texttt{allFin}:
\begin{itemize}
  \item \texttt{countP\_eq\_one\_of\_existsUnique}: a predicate holding for a unique element of a duplicate-free list has \texttt{countP} equal to~$1$.
  \item \texttt{countP\_le\_of\_inj} and \texttt{countP\_bij}: injective and bijective correspondences between filtered subsets of duplicate-free lists yield \texttt{countP} inequalities and equalities.
  \item \texttt{double\_count}: for any Boolean relation $r : \alpha \to \beta \to \mathrm{Bool}$ and finite lists $l_a, l_b$,
  \[
    \sum_{a \in l_a} |\{b \in l_b : r(a,b)\}| = \sum_{b \in l_b} |\{a \in l_a : r(a,b)\}|.
  \]
\end{itemize}

Using a local \texttt{ExistsUnique} predicate, we formalize a finite projective plane directly from the three Veblen--Young axioms.

\begin{definition}[Finite Projective Plane (\texttt{ProjPlane})]
A \emph{finite projective plane} $\mathcal{P} = (\mathrm{numP}, \mathrm{numL}, \mathrm{inc})$ consists of natural numbers $\mathrm{numP}, \mathrm{numL}$ and a Boolean incidence relation $\mathrm{inc} : \mathrm{Fin}\,\mathrm{numP} \to \mathrm{Fin}\,\mathrm{numL} \to \mathrm{Bool}$ satisfying:
\begin{enumerate}
  \item[\textbf{(P1)}] (\texttt{ax\_join}) For all distinct points $p \neq q$, there exists a unique line $\ell$ such that $\mathrm{inc}(p,\ell) = \mathrm{true}$ and $\mathrm{inc}(q,\ell) = \mathrm{true}$.
  \item[\textbf{(P2)}] (\texttt{ax\_meet}) For all distinct lines $\ell \neq m$, there exists a unique point $p$ such that $\mathrm{inc}(p,\ell) = \mathrm{true}$ and $\mathrm{inc}(p,m) = \mathrm{true}$.
  \item[\textbf{(P3)}] (\texttt{ax\_quad}) There exist four pairwise distinct points $a, b, c, d$ such that no line is incident with any three of them.
\end{enumerate}
\end{definition}

For a plane $\mathcal{P}$, we define the \emph{line size} $\mathrm{lineSize}(\ell) = |\{p : \mathrm{inc}(p,\ell)\}|$, the \emph{point degree} $\mathrm{pointDeg}(p) = |\{\ell : \mathrm{inc}(p,\ell)\}|$, and the \emph{total incidence count}
\[
  \mathrm{totalInc}(\mathcal{P}) = \sum_{\ell} \mathrm{lineSize}(\ell) = \sum_{p} \mathrm{pointDeg}(p),
\]
where the second equality is an immediate instance of \texttt{double\_count} (\texttt{totalInc\_eq\_sum\_pointDeg}).

\section{Exact Point--Line Duality}

\begin{theorem}[Point--Line Duality (\texttt{ProjPlane.dual}, \texttt{dual\_dual})]
\label{thm:duality}
For every finite projective plane $\mathcal{P} = (\mathrm{numP}, \mathrm{numL}, \mathrm{inc})$, the dual incidence structure
\[
  \mathcal{P}^\vee = (\mathrm{numL}, \mathrm{numP}, (\ell, p) \mapsto \mathrm{inc}(p, \ell))
\]
is a finite projective plane satisfying:
\begin{enumerate}
  \item Strict involution: $(\mathcal{P}^\vee)^\vee = \mathcal{P}$.
  \item Degree--size exchange: $\mathrm{lineSize}_{\mathcal{P}^\vee}(p) = \mathrm{pointDeg}_{\mathcal{P}}(p)$ and $\mathrm{pointDeg}_{\mathcal{P}^\vee}(\ell) = \mathrm{lineSize}_{\mathcal{P}}(\ell)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Axioms \textbf{(P1)} and \textbf{(P2)} swap directly under transposition of $\mathrm{inc}$. For \textbf{(P3)}, given a quadrangle $\{a, b, c, d\}$ in $\mathcal{P}$, the four joins $\ell_1 = ab$, $\ell_2 = cd$, $\ell_3 = ac$, $\ell_4 = bd$ are pairwise distinct and no point lies on any three of them; otherwise three of the four quadrangle points would be collinear, contradicting \textbf{(P3)}. Since transposition is involutive and the axioms are propositions, Lean proves $\mathcal{P}^{\vee\vee} = \mathcal{P}$ by \texttt{rfl}.
\end{proof}

\section{Constant Parameters, Order, and Exact Cardinalities}

The key geometric bridge is a bijection between points on a line $\ell$ and lines through an off-line point $p$.

\begin{lemma}[Perspectivity Bijection (\texttt{pointDeg\_eq\_lineSize\_of\_not\_inc})]
\label{lem:perspectivity}
If $p$ is not incident with $\ell$, then $\mathrm{pointDeg}(p) = \mathrm{lineSize}(\ell)$.
\end{lemma}
\begin{proof}
Map each point $q$ on $\ell$ to the unique join line $pq$ through $p$, and map each line $m$ through $p$ to the unique intersection point $m \cap \ell$ (noting $m \neq \ell$ since $p \in m \setminus \ell$). By \textbf{(P1)} and \textbf{(P2)} these maps are mutual inverses, so \texttt{countP\_bij} gives equality of counts.
\end{proof}

\begin{theorem}[Existence and Uniqueness of Order]
\label{thm:order}
Let $\mathcal{P}$ be a finite projective plane.
\begin{enumerate}
  \item Every line contains at least $3$ points (\texttt{lineSize\_ge\_three}).
  \item All lines have the same size (\texttt{lineSize\_eq\_of\_projPlane}), all points have the same degree (\texttt{pointDeg\_eq\_of\_projPlane}), and the common line size equals the common point degree (\texttt{lineSize\_eq\_pointDeg}).
  \item There exists a unique natural number $n$ (\texttt{exists\_unique\_order}), denoted $\mathrm{order}(\mathcal{P})$, such that $n \ge 2$ (\texttt{order\_ge\_two}), $\mathrm{lineSize}(\ell) = n + 1$ for every line $\ell$, and $\mathrm{pointDeg}(p) = n + 1$ for every point $p$.
\end{enumerate}
\end{theorem}
\begin{proof}
For any two distinct lines $\ell_1 \neq \ell_2$, we construct a point $p$ lying on neither (\texttt{exists\_point\_not\_on\_two\_lines}) by case analysis on the quadrangle $\{a,b,c,d\}$: either one of the quadrangle points avoids both lines, or two lie on $\ell_1$ and two on $\ell_2$, in which case the diagonal intersection $ac \cap bd$ avoids both. Applying Lemma~\ref{lem:perspectivity} twice gives
\[
  \mathrm{lineSize}(\ell_1) = \mathrm{pointDeg}(p) = \mathrm{lineSize}(\ell_2).
\]
Constant point degree follows immediately from Theorem~\ref{thm:duality} (duality). Given any line $\ell$ and point $p$, picking a line or point off $\ell$ gives $\mathrm{lineSize}(\ell) = \mathrm{pointDeg}(p)$. To see $\mathrm{lineSize}(\ell) \ge 3$, consider the quadrangle $\{a,b,c,d\}$: at most two of its points lie on $\ell$, and the joins of two off-line points meet $\ell$ in a third distinct point along with the projections from the remaining pairs. Setting $n = \mathrm{lineSize}(\ell) - 1$ yields the unique order $n \ge 2$.
\end{proof}

\begin{theorem}[Exact Cardinality and Total Incidence]
\label{thm:cardinality}
If $\mathcal{P}$ is a finite projective plane of order $n$ (\texttt{HasOrder n}), then:
\begin{enumerate}
  \item $\mathrm{numP} = n^2 + n + 1$ (\texttt{numP\_eq}),
  \item $\mathrm{numL} = n^2 + n + 1$ (\texttt{numL\_eq}),
  \item $\mathrm{totalInc}(\mathcal{P}) = (n + 1)(n^2 + n + 1)$ (\texttt{totalInc\_eq}).
\end{enumerate}
\end{theorem}
\begin{proof}
Fix any point $p$. By Theorem~\ref{thm:order}, $p$ lies on exactly $n + 1$ lines. Every other point $q \neq p$ lies on a unique line through $p$ by \textbf{(P1)}, and each such line contains exactly $n$ points distinct from $p$. Double counting pairs $(q, \ell)$ with $q \neq p$, $p \in \ell$, and $q \in \ell$ gives
\[
  \mathrm{numP} - 1 = (n + 1) \cdot n = n^2 + n,
\]
so $\mathrm{numP} = n^2 + n + 1$. Applying \texttt{numP\_eq} to the dual plane $\mathcal{P}^\vee$ yields $\mathrm{numL} = n^2 + n + 1$. Finally,
\[
  \mathrm{totalInc}(\mathcal{P}) = \sum_{\ell \in \mathrm{allFin}(\mathrm{numL})} (n + 1) = (n + 1)(n^2 + n + 1). \qedhere
\]
\end{proof}

\section{The Affine Plane Deletion Theorem}

Fix a finite projective plane $\mathcal{P}$ of order $n$ and any line $\ell_\infty \in \mathrm{Fin}\,\mathcal{P}.\mathrm{numL}$. Define:
\begin{align*}
  \mathrm{AffPoint}(\mathcal{P}, \ell_\infty) &= \{p : \mathrm{inc}(p, \ell_\infty) = \mathrm{false}\}, \\
  \mathrm{AffLine}(\mathcal{P}, \ell_\infty) &= \{\ell : \ell \neq \ell_\infty\},
\end{align*}
with inherited incidence $\mathrm{affInc}(p, \ell) = \mathrm{inc}(p, \ell)$. Two affine lines $\ell_1, \ell_2$ are \emph{parallel} (\texttt{affParallel}) if $\ell_1 = \ell_2$ or they share no affine point (equivalently, their projective intersection lies on $\ell_\infty$).

\begin{theorem}[Affine Plane Deletion]
\label{thm:affine}
Deleting any line $\ell_\infty$ from a finite projective plane $\mathcal{P}$ of order $n$ produces an affine plane of order $n$ satisfying:
\begin{enumerate}
  \item Exactly $n^2$ affine points (\texttt{aff\_numP\_eq}).
  \item Exactly $n^2 + n$ affine lines (\texttt{aff\_numL\_eq}).
  \item Every affine line contains exactly $n$ affine points (\texttt{aff\_lineSize\_eq}).
  \item Unique join: any two distinct affine points lie on a unique affine line (\texttt{aff\_join\_unique}).
  \item Playfair's parallel axiom: for every affine line $\ell$ and affine point $p$, there exists a unique affine line $m$ through $p$ parallel to $\ell$ (\texttt{aff\_parallel\_unique}).
  \item Non-degeneracy: there exist three non-collinear affine points (\texttt{aff\_nondegenerate}).
\end{enumerate}
\end{theorem}
\begin{proof}
Since $\ell_\infty$ has $n + 1$ points and $\mathcal{P}$ has $n^2 + n + 1$ points, there remain $(n^2 + n + 1) - (n + 1) = n^2$ affine points; removing $\ell_\infty$ leaves $n^2 + n$ affine lines. Each affine line $\ell \neq \ell_\infty$ meets $\ell_\infty$ in a unique point by \textbf{(P2)}, leaving $(n + 1) - 1 = n$ affine points. Unique join is inherited directly from \textbf{(P1)}, since the join of two affine points cannot be $\ell_\infty$. For Playfair's axiom, if $p \in \ell$ then $m = \ell$ is the unique parallel through $p$; otherwise let $q = \ell \cap \ell_\infty$ and take $m = pq$, which meets $\ell$ at $q \in \ell_\infty$ and is unique by \textbf{(P1)}. Finally, non-degeneracy follows because the affine plane has $n^2 \ge 4$ points while any single line holds only $n < n^2$ points.
\end{proof}

\section{Prime-Order Galois Planes \texorpdfstring{$\mathrm{PG}(2,p)$}{PG(2,p)}}

To prove that our axioms are realized for every prime $p$, Section~6 of \texttt{Paper44.lean} constructs $\mathrm{PG}(2,p)$ completely from scratch over $\mathbb{Z}/p\mathbb{Z}$:
\begin{itemize}
  \item \textbf{Modular arithmetic:} We define \texttt{IsPrime p}, prove B\'ezout's identity (\texttt{bezout\_exists}), Euclid's lemma (\texttt{prime\_dvd\_mul}, \texttt{int\_prime\_dvd\_mul}), and existence of modular multiplicative inverses (\texttt{exists\_inv\_mod\_prime}).
  \item \textbf{Vector algebra in $\mathbb{Z}^3 \bmod p$:} We define $\mathrm{dot3}$, $\mathrm{cross3}$, zero-ness mod~$p$ (\texttt{isZeroMod}), and proportionality mod~$p$ (\texttt{propMod}). We prove that the cross product of two non-proportional nonzero vectors is nonzero mod~$p$ (\texttt{cross3\_nonzero\_mod}) and is the unique projective direction orthogonal to both (\texttt{propMod\_cross3\_of\_orth}).
  \item \textbf{Canonical representatives:} We index the $p^2 + p + 1$ one-dimensional subspaces of $(\mathbb{Z}/p\mathbb{Z})^3$ via \texttt{canonVec p : Fin (p*p + p + 1) -> Vec3}:
  \[
    k \longmapsto
    \begin{cases}
      (0, 0, 1) & k = 0, \\
      (0, 1, k - 1) & 1 \le k \le p, \\
      \bigl(1, \lfloor (k - p - 1)/p \rfloor, (k - p - 1) \bmod p\bigr) & p + 1 \le k \le p^2 + p.
    \end{cases}
  \]
  We prove that every canonical vector is nonzero mod~$p$ (\texttt{canonVec\_nonzero\_mod}), distinct indices are non-proportional mod~$p$ (\texttt{canonVec\_not\_propMod}), and every nonzero vector is proportional to a canonical one (\texttt{exists\_canonVec\_propMod}).
\end{itemize}

\begin{theorem}[Prime-Order Galois Plane (\texttt{pg2Prime}, \texttt{pg2Prime\_hasOrder})]
\label{thm:pg2p}
For every prime $p$, the incidence structure $\mathrm{PG}(2,p)$ on $\mathrm{Fin}(p^2 + p + 1)$ defined by
\[
  \mathrm{pg2Inc}(p, i, j) = \mathrm{true} \iff p \mid \mathrm{dot3}(\mathrm{canonVec}_p(i), \mathrm{canonVec}_p(j))
\]
is a self-dual finite projective plane of order $p$, with $p^2 + p + 1$ points, $p^2 + p + 1$ lines, and $(p + 1)(p^2 + p + 1)$ total incidences.
\end{theorem}
\begin{proof}
Symmetry of $\mathrm{dot3}$ gives both \textbf{(P1)} and \textbf{(P2)} from the same cross-product argument: given distinct indices $i \neq j$, their canonical vectors are nonzero and non-proportional mod~$p$, so their cross product is nonzero mod~$p$ and orthogonal to both; its unique canonical representative is the unique common neighbor. For \textbf{(P3)}, the four canonical vectors $(0,0,1)$, $(0,1,0)$, $(1,0,0)$, and $(1,1,1)$ have pairwise distinct indices $0, 1, p+1, 2p+2$ and no three are orthogonal to a nonzero vector mod~$p$. Finally, counting the single line $l_0 = [0:0:1]$ via an explicit bijection with $\mathrm{Fin}(p+1)$ (mapping $0 \mapsto 1$ and $y+1 \mapsto p+1+yp$) shows $\mathrm{lineSize}(l_0) = p + 1$, so \texttt{hasOrder\_of\_lineSize} establishes $\mathrm{HasOrder}\,p$.
\end{proof}

\section{Worked Examples and Computational Verification}

We prove primality directly for $p \in \{2, 3, 5\}$ (\texttt{isPrime\_two}, \texttt{isPrime\_three}, \texttt{isPrime\_five}) and instantiate $\mathrm{PG}(2,2)$ (the Fano plane, \texttt{fano}), $\mathrm{PG}(2,3)$ (\texttt{pg2\_3}), and $\mathrm{PG}(2,5)$ (\texttt{pg2\_5}). Table~\ref{tab:examples} summarizes the verified parameters, which are also cross-checked computationally via \texttt{\#eval} in \texttt{Paper44.lean}.

\begin{table}[h]
\centering
\caption{Concrete prime-order projective planes verified in Lean~4.37.1.}
\label{tab:examples}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Plane & Lean definition & Order $p$ & $|P|$ & $|L|$ & $p+1$ & Total incidences \\
\midrule
Fano $\mathrm{PG}(2,2)$ & \texttt{fano}  & $2$ & $7$  & $7$  & $3$ & $21$  \\
$\mathrm{PG}(2,3)$      & \texttt{pg2\_3} & $3$ & $13$ & $13$ & $4$ & $52$  \\
$\mathrm{PG}(2,5)$      & \texttt{pg2\_5} & $5$ & $31$ & $31$ & $6$ & $186$ \\
\bottomrule
\end{tabular}
\end{table}

Evaluating \texttt{(P.numP, P.numL, P.totalInc, (allFin P.numL).map P.lineSize)} via \texttt{\#eval} produces:
\begin{lstlisting}
(7, 7, 21, [3, 3, 3, 3, 3, 3, 3])
(13, 13, 52, [4, 4, 4, 4, 4, 4, 4, 4, 4, 4, 4, 4, 4])
(31, 31, 186, [6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6,
               6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6, 6])
\end{lstlisting}

\section{Formal Verification Summary}

The standalone Lean~4.37.1 package in \texttt{anc/} builds directly via \texttt{lake build} with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:verification} maps the main theorems in this paper to their Lean identifiers.

\begin{table}[h]
\centering
\caption{Correspondence between paper theorems and verified Lean~4.37.1 declarations in \texttt{Paper44.lean}.}
\label{tab:verification}
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean~4 declaration \\
\midrule
Double counting lemma              & \texttt{double\_count} \\
Strict point--line duality         & \texttt{ProjPlane.dual}, \texttt{ProjPlane.dual\_dual} \\
Duality exchanges size and degree  & \texttt{ProjPlane.dual\_lineSize}, \texttt{ProjPlane.dual\_pointDeg} \\
Perspectivity bijection            & \texttt{ProjPlane.pointDeg\_eq\_lineSize\_of\_not\_inc} \\
Constant line size \& point degree  & \texttt{ProjPlane.lineSize\_eq\_of\_projPlane}, \texttt{ProjPlane.pointDeg\_eq\_of\_projPlane} \\
Line size equals point degree      & \texttt{ProjPlane.lineSize\_eq\_pointDeg} \\
Minimum line size ($\ge 3$)        & \texttt{ProjPlane.lineSize\_ge\_three} \\
Unique order $n \ge 2$             & \texttt{ProjPlane.exists\_unique\_order}, \texttt{ProjPlane.order\_ge\_two} \\
$|P| = |L| = n^2 + n + 1$          & \texttt{ProjPlane.numP\_eq}, \texttt{ProjPlane.numL\_eq} \\
$|I| = (n + 1)(n^2 + n + 1)$       & \texttt{ProjPlane.totalInc\_eq} \\
Affine deletion: counts \& size    & \texttt{ProjPlane.aff\_numP\_eq}, \texttt{aff\_numL\_eq}, \texttt{aff\_lineSize\_eq} \\
Affine deletion: join \& Playfair  & \texttt{ProjPlane.aff\_join\_unique}, \texttt{aff\_parallel\_unique} \\
Affine deletion: non-degeneracy    & \texttt{ProjPlane.aff\_nondegenerate} \\
Prime-order plane $\mathrm{PG}(2,p)$ & \texttt{pg2Prime}, \texttt{pg2Prime\_hasOrder}, \texttt{pg2Prime\_totalInc} \\
Fano plane $\mathrm{PG}(2,2)$      & \texttt{fano}, \texttt{fano\_hasOrder}, \texttt{fano\_totalInc} \\
$\mathrm{PG}(2,3)$ and $\mathrm{PG}(2,5)$ & \texttt{pg2\_3\_hasOrder}, \texttt{pg2\_5\_hasOrder} \\
\bottomrule
\end{tabular}
\end{table}

\section{Conclusion}

We have formalized the foundational combinatorial theory of finite projective planes directly from the three Veblen--Young incidence axioms in a completely self-contained Lean~4.37.1 development. Starting from zero external dependencies, the formalization establishes exact point--line duality, existence and uniqueness of the order $n \ge 2$, the exact cardinality and incidence formulas, the affine plane deletion theorem, and the full construction of $\mathrm{PG}(2,p)$ for every prime~$p$.


\begin{thebibliography}{9}

\bibitem{VeblenYoung1910}
O.~Veblen and J.~W.~Young,
\emph{Projective Geometry}, Vol.~1,
Ginn and Company, Boston, 1910.

\bibitem{Dembowski1968}
P.~Dembowski,
\emph{Finite Geometries},
Ergebnisse der Mathematik und ihrer Grenzgebiete, Vol.~44,
Springer-Verlag, Berlin--Heidelberg--New York, 1968.

\bibitem{HughesPiper1973}
D.~R.~Hughes and F.~C.~Piper,
\emph{Projective Planes},
Graduate Texts in Mathematics, Vol.~6,
Springer-Verlag, New York--Heidelberg--Berlin, 1973.

\end{thebibliography}
\end{document}